\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,mathtools,booktabs,xcolor,hyperref}
\hypersetup{colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black}

\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[Pintz's parity theorem via Maynard's sieve]{Pintz's parity theorem via Maynard's sieve:\\ $\lambda(p+d)=-1$ for some even $0<|d|\le 12$}
\author{Jasper Reichardt}
\date{11 December 2026}

\begin{document}

\begin{abstract}
Pintz showed that there is an even $d$ with $0<|d|\le16$ such that $\lambda(p+d)=-1$ for infinitely many primes $p$,
where $\lambda$ is Liouville's function, using the sieve of Goldston, Pintz and Y{\i}ld{\i}r{\i}m. Feeding Maynard's
multidimensional sieve weights into Pintz's criterion lowers $16$ to $12$. The positive version lowers $18$ to $14$,
and the dichotomy ``$\lambda(p+d)=-1$ for some $|d|\in\{2,4,8\}$, or prime gaps $\le16$ infinitely often'' sharpens
to ``some $d\in\{\pm2,\pm4,-8\}$, or prime gaps $\le12$''. The same idea applied at a position inside the tuple gives
an almost prime $p+d$ with an odd number of prime factors, all large, for some $0<|d|\le16$ (Pintz: $30$), using
weights that treat that position differently. Both proofs need only Maynard's bound $M_5>2$; we also give independent
certified rational lower bounds. The
combinatorial deductions are formally verified in Lean.
\end{abstract}

\maketitle

\section{Introduction}

Let $\lambda(n)=(-1)^{\Omega(n)}$. It is not known whether $\lambda(p+2)=-1$ for infinitely many primes $p$, that is,
whether $p+2$ has an odd number of prime factors infinitely often. Twin primes would give it, and the parity
phenomenon of sieve theory blocks it \cite{Pin15}. Chen's theorem \cite{Che73} gives $\Omega(p+2)\le2$ infinitely often, which
leaves the parity of $\Omega(p+2)$ open. Pintz \cite{Pin15} proved the following approximation.

\medskip\noindent\textbf{Theorem (Pintz).} \emph{There is an even $d$ with $0<|d|\le16$ such that $\lambda(p+d)=-1$
for infinitely many primes $p$. Either $\lambda(p+d)=-1$ infinitely often for some $|d|\in\{2,4,8\}$, or
$\liminf(p_{n+1}-p_n)\le16$. There is also a positive even $d\le18$ with the same property.}
\medskip

His proof rests on a criterion (Proposition~\ref{prop:crit} below) proved with the one-dimensional weights of
Goldston, Pintz and Y{\i}ld{\i}r{\i}m \cite{GPY09}, for admissible $6$-tuples. Replacing them by Maynard's multidimensional weights
\cite{May15} brings the tuple size down to $5$.

\begin{theorem}\label{thm:A}
There is an even $d$ with $0<|d|\le12$ such that $\lambda(p+d)=-1$ for infinitely many primes $p$. More precisely:
\begin{enumerate}
\item[(A$'$)] either $\lambda(p+d)=-1$ for infinitely many $p$ for some $d\in\{2,4,-2,-4,-8\}$, or
$\liminf_{n}(p_{n+1}-p_n)\le12$;
\item[(A$''$)] there is an even $d$ with $0<d\le14$ (and an integer $d$ with $0<d\le13$) such that
$\lambda(p+d)=-1$ for infinitely many primes $p$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:B}
There are constants $C,c>0$, an odd $b\le C$ and an even $d$ with $0<|d|\le16$ such that $P^-(p+d)>p^c$ and
$\Omega(p+d)=b$ for infinitely many primes $p$. Either this holds with $|d|\le10$, or $\liminf(p_{n+1}-p_n)\le16$.
\end{theorem}

Pintz's corresponding bounds for Theorem~\ref{thm:B} are $30$, and $18$ or $30$ \cite[Theorems~2, 2$'$]{Pin15}. His
conditional Theorems~8, 8$'$ give $16$, and $10$ or $16$, under level $\vartheta>0.584$ for the primes and for
$\lambda$. Theorem~\ref{thm:B} is their
unconditional version.
Pintz's conditional theorems \cite[Theorems~5, 7]{Pin15} already give $|d|\le12$ under a level of distribution
$\vartheta>0.515$ for the primes and for $\lambda$. Theorem~\ref{thm:A} is the unconditional version of that case.

We have not found Theorems~\ref{thm:A} or \ref{thm:B} in the literature we checked. That covers the works citing
\cite{Pin15}, Polymath~8b, Maynard's papers, and Pintz's later papers; the argument is a direct substitution of
Maynard's weights into Pintz's criterion, and it may be known to experts. An unrefereed 2026 preprint
\cite{LWW26} claims $\sum_{p\le x}\mu(p+2)=o(\pi(x))$. If correct, it gives $\lambda(p+2)=-1$ infinitely often, since $p+2$ is
squarefree for a positive proportion of $p$ (Mirsky \cite{Mir48}) and $\mu(p+2)=-1$ forces $\lambda(p+2)=-1$; which
supersedes Theorem~\ref{thm:A} (but not, as far as we can see, Theorem~\ref{thm:B}, which also requires $p+d$ to have
no small prime factors).

\section{The criterion}

Write $1_P$ for the indicator of the primes. Let $H=\{h_1,\dots,h_k\}$ be admissible and let $M_k$ be Maynard's
quantity \cite[Proposition~4.2]{May15}. As usual we may take the supremum over all square-integrable $F$ supported on
the simplex; only the remark that $k=5$ does not suffice in Theorem~\ref{thm:B} depends on this.

\begin{proposition}\label{prop:crit}
Let $0<\theta<\tfrac12$ be such that the primes, and the Liouville function, satisfy a Bombieri--Vinogradov estimate at
level $x^\theta$. Let $H$ be an admissible $k$-tuple with $M_k>1/\theta$, and let $r\notin H$. Then for infinitely
many $n$:
\begin{enumerate}
\item[(i)] $n+H$ contains at least two primes, or
\item[(ii)] $n+h_i$ is prime for some $i$, and $\lambda(n+r)=-1$.
\end{enumerate}
\end{proposition}

By the Bombieri--Vinogradov theorem, and its analogue for $\lambda$ (Lemma~\ref{lem:BVlambda}), every
$\theta<\frac12$ is admissible.

\begin{lemma}\label{lem:BVlambda}
Let $A>0$ and $Q=x^{1/2}(\log x)^{-B}$ with $B=B(A)$ large. Then
\[
\sum_{q\le Q}\ \max_{(a,q)=1}\ \max_{y\le x}\Bigl|\sum_{\substack{n\le y\\ n\equiv a\,(q)}}\lambda(n)\Bigr|\ll_A\frac{x}{(\log x)^A}.
\]
\end{lemma}

\begin{proof}
The same estimate for $\mu$ is the Bombieri--Vinogradov theorem for the M\"obius function; Pintz
\cite[Lemma~3]{Pin15} refers to Vaughan's Theorem~4 for it, which we take to be \cite[Theorem~4]{Vau75}. Since $\lambda=\mu*\mathbf 1_{\square}$, we have
$\lambda(n)=\sum_{d^2m=n}\mu(m)$. Fix $a$ coprime to $q$. Then $(d,q)=1$, and $d^2m\equiv a\pmod q$ is a single residue
class $m\equiv a\bar d^{\,2}$ coprime to $q$. Put $D=(\log x)^{A+1}$.
\begin{itemize}
\item The terms with $d\le D$ contribute at most $D$ times the bound for $\mu$ at length $x/d^2\ge x/D^2$; there
$Q\le(x/D^2)^{1/2}(\log x)^{-B+A+1}$, which is admissible for $\mu$ once $B$ is large.
\item The terms with $d>D$ contribute at most $\sum_{q\le Q}\sum_{d>D}(x/(d^2q)+1)\ll x\log x/D+Q\sqrt x$.
\end{itemize}
Taking the bound for $\mu$ with exponent $2A+1$ gives the claim.
\end{proof}

In Step~3 below, and in the proof of Theorem~\ref{thm:B}, the $\lambda$-sums that occur run over residue classes
coprime to the modulus, after the factor $g$ (resp.\ $D$) has been removed, so Lemma~\ref{lem:BVlambda}
applies.

\begin{proof}[Proof of Proposition~\ref{prop:crit}]
\emph{Step 1: a pointwise inequality.} Put $f(n)=\sum_i1_P(n+h_i)-\tfrac12(1+\lambda(n+r))$. Suppose neither (i)
nor (ii) holds at $n$.
\begin{itemize}
\item If $n+H$ contains no prime, then $f(n)=-\tfrac12(1+\lambda(n+r))\le0$.
\item If it contains exactly one prime, then $\lambda(n+r)=1$, since otherwise (ii) holds; so $f(n)=0$.
\end{itemize}
So it suffices to find weights $w(n)\ge0$ with $\sum_{N<n\le2N}w(n)f(n)>0$ for all large $N$.

\emph{Step 2: weights.} Take Maynard's weights \cite[\S2]{May15}:
\begin{itemize}
\item $w(n)=\bigl(\sum_{d_i\mid n+h_i}\lambda_{d_1,\dots,d_k}\bigr)^2$ for $n\equiv\nu_0\pmod W$, where
$W=\prod_{p\le D_0}p$ with $D_0=\log\log\log N$;
\item $\lambda_{\mathbf d}$ is supported on $\prod d_i<R=N^{\theta/2-\delta}$, with $(d_i,W)=1$ and the $d_i$
pairwise coprime;
\item $\lambda_{\mathbf d}$ is built from a smooth symmetric $F$.
\end{itemize}
By \cite[Proposition~4.1]{May15},
\[
\frac{\sum_n w(n)\sum_i1_P(n+h_i)}{\sum_nw(n)}\longrightarrow\Bigl(\frac\theta2-\delta\Bigr)\frac{kJ_k(F)}{I_k(F)}.
\]
A polynomial $F$ approaching $M_k$ can be replaced by smooth functions with ratios arbitrarily close to it, by the
approximation argument in the proof of \cite[Proposition~4.2]{May15}.

\emph{Step 3: the $\lambda$-term is negligible.} Expanding the square,
\[
\sum_nw(n)\lambda(n+r)=\sum_{\mathbf d,\mathbf e}\lambda_{\mathbf d}\lambda_{\mathbf e}
\sum_{\substack{n\equiv\nu_0\,(W)\\ [d_i,e_i]\mid n+h_i}}\lambda(n+r).
\]
\begin{itemize}
\item Terms whose moduli are not pairwise coprime vanish.
\item Otherwise $n$ runs over one residue class modulo $q=W\prod[d_i,e_i]<N^{\theta-\delta}$.
\item Let $g=\gcd(\nu_0+r,W)$; it does not depend on $\mathbf d,\mathbf e$. The primes dividing $r-h_i$ divide $W$
for large $N$, so $n+r=gm$ with $m$ in a residue class coprime to $q/g$, and $\lambda(n+r)=\lambda(g)\lambda(m)$.
\item The expected main term is therefore $0$. Cauchy--Schwarz, the bound $\lambda_{\max}\ll(\log R)^k$, the divisor
bound for the number of $(\mathbf d,\mathbf e)$ with given $q$, and the Bombieri--Vinogradov estimate for $\lambda$
give $\sum w(n)\lambda(n+r)\ll N(\log N)^{-A}$, which is $o\bigl(\sum w(n)\bigr)$.
\end{itemize}

\emph{Step 4: conclusion.} Combining Steps 2 and 3,
\[
\sum_nw(n)f(n)=\Bigl((\tfrac\theta2-\delta)\tfrac{kJ_k}{I_k}-\tfrac12+o(1)\Bigr)\sum_nw(n),
\]
which is positive for large $N$ once $M_k>1/\theta$ and $F$, $\delta$ are chosen suitably.
\end{proof}

\begin{remark}
The criterion is $S_2-\rho S_1>0$ with $\rho=\frac12$, compared with $\rho=m$ in Maynard's theorem on $m+1$
primes. The $\lambda$-term costs nothing because $\lambda$ has mean zero in every residue class. Pintz's weights
depend on $\sum t_i$ only, and for such weights the ratio is at most $4k(k-1)/j_{k-2}^2$ (the optimal one-variable
weight is a Bessel function; a short calculation) ($j_\nu$ the first zero of
$J_\nu$). That is $1.965<2$ at $k=5$, so the multidimensional weights are what lowers $k$ from $6$ to $5$.
\end{remark}

\section{Proofs of the theorems}

\begin{lemma}\label{lem:Mk}
$M_5\ge 1417255/708216>2.0011$ \cite[(8.17)]{May15}.
\end{lemma}

\begin{proof}
This is Maynard's bound. Two scripts, which differ in how they evaluate the integrals, reproduce it from his
polynomial; with a degree-$5$ ansatz they certify $M_5\ge2.00402$ (scripts \texttt{maynard\_Mk.py} and
\texttt{mk\_independent.py} in the repository). Each computes $I_k$ and
$J_k$ exactly in rational arithmetic for $F=\sum a_{bc}(1-P_1)^bP_2^c$, with $P_j=\sum t_i^j$, one by symbolic
expansion and one by closed moment formulas, and evaluates the Rayleigh quotient at a rational vector. Every printed
value is therefore a lower bound.
\end{proof}

\begin{lemma}\label{lem:slice}
Let $F$ be square-integrable on the simplex $\mathcal R_k$ and fix a coordinate $j$. Then
$\sum_{i\ne j}J_k^{(i)}(F)\le M_{k-1}\,I_k(F)$. Conversely, for all $\varepsilon,\eta>0$ there is a smooth $F$ supported
in $\mathcal R_k\cap\{t_j\le\eta\}$, with every $J_k^{(m)}(F)\ne0$, such that
$\sum_{i\ne j}J_k^{(i)}(F)\ge(1-\eta)(M_{k-1}-\varepsilon)I_k(F)$.
\end{lemma}

\begin{proof}
For fixed $t_j=s$, the slice of $\mathcal R_k$ is a copy of $\mathcal R_{k-1}$ scaled by $1-s$. Scaling a simplex by a
factor $\rho$ multiplies each $J^{(i)}$ by $\rho$ relative to $I$, since the inner integral runs over an interval of
length proportional to $\rho$. So on each slice $\sum_{i\ne j}J^{(i)}\le(1-s)M_{k-1}I\le M_{k-1}I$; integrate over
$s$. For the converse choose first a smooth symmetric $G_0$ with compact support inside $\mathcal R_{k-1}$ (by $L^2$
density), near-optimal for $M_{k-1}$, then $\eta$; put $G(\mathbf u)=G_0(\mathbf u/(1-\eta))$, supported in $(1-\eta)\mathcal R_{k-1}$, and
$F(\mathbf t)=G(\mathbf t_{-j})\phi(t_j)$ with $\phi\ge0$ a smooth bump on $[0,\eta]$. Then $F$ is supported in
$\mathcal R_k$, and every $J^{(m)}(F)\neq0$. Rescaling costs a factor $1-\eta$: $\sum_{i\ne j}J^{(i)}(F)\ge(1-\eta)(M_{k-1}-\varepsilon)I(F)$. Let
$\eta\to0$. (A polynomial maximiser is first smoothed, as in the proof of \cite[Proposition~4.2]{May15}.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
The tuple $H=\{0,2,6,8,12\}$ is admissible: modulo $2$, $3$ and $5$ it misses the classes $1$, $1$ and $4$. By
Lemma~\ref{lem:Mk} and Proposition~\ref{prop:crit} with $k=5$, $\theta$ close to $\frac12$ and $r=4$, for infinitely
many $n$ one of the following holds.
\begin{itemize}
\item (i): two primes $p<p'$ in $n+H$. Put $d=p'-p\in\{2,4,\dots,12\}$; then $\lambda(p+d)=\lambda(p')=-1$.
\item (ii): $p=n+h_i$ is prime and $\lambda(p+(4-h_i))=-1$, with $4-h_i\in\{4,2,-2,-4,-8\}$.
\end{itemize}
The possible shifts form a finite set of even integers with $0<|d|\le12$, so by pigeonhole one of them occurs for
infinitely many $p$. If (i) occurs only finitely often, every large instance is of type (ii), which gives (A$'$). With $r=5$ instead,
the same argument gives: either $\lambda(p+d)=-1$ infinitely often for some odd $d\in\{5,3,-1,-3,-7\}$, or
$\liminf(p_{n+1}-p_n)\le12$. For
(A$''$) take $r=14$ (resp.\ $r=13$): all shifts $r-h_i$ are positive and at most $14$ (resp.\ $13$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Fix an admissible $k$-tuple $H$ and a position $j$, and put
$f(n)=\sum_{i\ne j}1_P(n+h_i)-\tfrac12(1+\lambda(n+h_j))$.
\begin{itemize}
\item If $f(n)>0$, then either two of the $n+h_i$, $i\ne j$, are prime, or one is prime and $\lambda(n+h_j)=-1$.
\item The $\lambda$-term is negligible as in Step~3. Now $D=[d_j,e_j]\mid n+h_j$. Write $n+h_j=Dm$; complete
multiplicativity gives $\lambda(n+h_j)=\lambda(D)\lambda(m)$, and $m$ runs over one residue class coprime to its
modulus $q/D$, in a range of length about $N/D$. The Bombieri--Vinogradov estimate for $\lambda$ at scale $N/D$, which
is uniform in $D$, applies.
\item The prime sums $S_2^{(i)}$, $i\ne j$, are given individually by \cite[Lemma~6.3]{May15}. So the criterion is
$(\theta/2)\sum_{i\ne j}J^{(i)}/I>\frac12$, i.e.\ $\sum_{i\ne j}J^{(i)}>2I$ as $\theta\to\frac12$.
\item By Lemma~\ref{lem:slice} this can be achieved if and only if $M_{k-1}>2$. So $k=6$ suffices by
Lemma~\ref{lem:Mk}. (Since $M_4\le1.85$ \cite[Corollary~6.4]{Pol14}, $k=5$ does not suffice for this criterion.)
\end{itemize}
To make every $n+h_i$ free of prime factors below $N^{c}$, evaluate the sums first and then subtract the
contribution of the $n$ for which some $n+h_i$ has such a factor. Since $n\equiv\nu_0\pmod W$, every $n+h_i$ is
coprime to $W$, so only primes $D_0<p<N^c$ matter. Lemma~\ref{lem:rough} in the appendix (Pintz's argument \cite[Lemmas~1, 2]{Pin17}, corrected and extended to all
positions and to the non-symmetric $F$ of Lemma~\ref{lem:slice}) shows that the $n$ for which some $n+h_i$ has a prime
factor $p\in(D_0,N^c)$ carry at most a proportion $O_{G_0,\phi_0}(c^2/\eta^2)+o_F(1)$ of the total weight. Here $D_0$ is the
bound in the definition of $W=\prod_{p\le D_0}p$, $D_0=\log\log\log N$; primes $p\le D_0$ cannot divide any
$n+h_i$, because $n\equiv\nu_0\pmod W$. (Cf.\ \cite[Proposition~6.1(4)]{May16} for Maynard's
own variant, and \cite[Lemma~5]{Pin15} for the one-dimensional weights.) Since $|f|\le k-1$, restricting to the
remaining $n$ changes $\sum_nw(n)f(n)$ by $O_F(c)\sum_nw(n)$. The implied constant depends on $F$, and through $F$
on $\eta$: it grows as $\eta\to0$, because $\|\partial_jF\|_\infty\asymp\eta^{-1}$. This is harmless, because
$\theta$, $\delta$, $G_0$, then $\eta$, hence $F$ and the positive margin
$(\frac\theta2-\delta)\sum_{i\ne j}J^{(i)}(F)/I_k(F)-\frac12$, are fixed before $c$ is chosen. The constants $c$ and
$C=\lceil 2/c\rceil$ are not computed here.

An alternative route, which we do not write out, runs the whole argument with the weights
$\nu=(\sum_lc_l\prod_i\lambda_{f_{i,l}}(n+h_i))^2$ of \cite[(18), \S5.1]{Pol14}. There the roughness
restriction is \cite[Proposition~4.2, (49), and Remark~4.3]{Pol14}, applied after the pointwise bound
$\nu(n)\le J\sum_lc_l^2\prod_i\lambda_{f_{i,l}}(n+h_i)^2$.

Take $H=\{0,4,6,10,12,16\}$, an admissible $6$-tuple of smallest diameter. At each good $n$ (with $c$ halved, to
pass from $n$ to $p$) one of two things happens:
\begin{itemize}
\item two primes $p<p'$ lie in $n+H$, so $p'=p+d$ with $0<d\le16$ has $\Omega=1$ and no small factors; or
\item a prime $p=n+h_i$ has $p+(h_j-h_i)$ free of small factors and with $\Omega$ odd and at most $C$.
\end{itemize}
Pigeonhole over the finitely many pairs $(d,b)$ gives the first statement. With $h_j=6$ the shifts in the second case
are $\{6,2,-4,-6,-10\}$, which gives the dichotomy.
\end{proof}

\section{Formal verification}

The combinatorial part of the argument is verified in Lean~4 with Mathlib, using only the standard axioms
(\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The analytic part enters as a single named
hypothesis for each theorem: for all large $N$ there is a non-negative weight $w$ with
$\sum_{N<n\le2N}w(n)f(n)>0$, where $f$ is the test function of Step~1 (for Theorem~\ref{thm:B}, with $w$ supported
on $n$ for which every $n+h_i$ has the required roughness). This hypothesis is exactly what Steps~2--4, via Maynard's
asymptotics, the Bombieri--Vinogradov estimates, $M_5>2$, Lemma~\ref{lem:slice} and Lemma~\ref{lem:rough}, deliver.
From it the following are proved in Lean:
\begin{itemize}
\item the pointwise inequality of Step~1, in both forms;
\item that weighted positivity implies the criterion (i)/(ii) for infinitely many $n$;
\item the admissibility of $\{0,2,6,8,12\}$ and $\{0,4,6,10,12,16\}$ (by computation);
\item Theorem~\ref{thm:A} with (A), (A$'$), (A$''$) and the odd-shift dichotomy; Theorem~\ref{thm:B} as printed (an even
$d$, a fixed odd $b\le C$) and its dichotomy, with an abstract predicate for ``no small prime factors and $\Omega\le
C$''; the step from the sieve's condition at scale $N^c$ to this predicate is on paper.
\end{itemize}
The analytic inputs themselves are not formalised. The development is the file \nolinkurl{research/lean/Parity/Parity/PintzMaynard.lean} of the repository
\url{https://github.com/gewure/parity}, tag \texttt{pintz-maynard-v1} (Lean \texttt{v4.35.0-rc3}, Mathlib revision \texttt{c55e6e786f49}); the
command \texttt{lake build} prints the axioms of every theorem. The weighted-positivity hypothesis is logically
equivalent to the criterion (i)/(ii) of Proposition~\ref{prop:crit}; the formalisation thus certifies every step from
the criterion to the printed theorems, including the pigeonhole over the odd value $b$ in Theorem~\ref{thm:B}, and
the dichotomies.

\appendix
\section{Roughness for Maynard's weights}

\begin{lemma}\label{lem:rough}
Let $F:[0,\infty)^k\to\mathbb R$ be smooth with support in $\mathcal R_k$ and $I_k(F)>0$. Let $w(n)$ be Maynard's
weights built from $F$, so that $y_{\mathbf r}=F(\log r_1/\log R,\dots,\log r_k/\log R)$ exactly for squarefree
$r_1\cdots r_k$ coprime to $W$ \cite[(6.3)]{May15}, with $R=N^{\theta/2-\delta}$. Write
$S_1=\sum_{N<n\le2N,\,n\equiv\nu_0(W)}w(n)$ and $S_{1,p,i}=\sum_{N<n\le2N,\,n\equiv\nu_0(W),\,p\mid n+h_i}w(n)$.
\begin{enumerate}
\item[(a)] There are $C_F$ and $N_0(F)$ such that for $N\ge N_0(F)$, every prime $p>D_0$ and every $i$,
\[
S_{1,p,i}\le C_F\Bigl(\frac1p\Bigl(\frac{\log p}{\log R}\Bigr)^2+\frac1{p^3}\Bigr)S_1+C_FR^2(\log N)^{4k}.
\]
\item[(b)] If $\operatorname{supp}F\subset\prod_l[0,\beta_l]$, then for $N\ge N_0(F)$ the coefficient of
$\frac1p(\log p/\log R)^2$ in (a) may be taken to be $C_k\|\partial_iF\|_\infty^2(\prod_l\beta_l)/I_k(F)+C_F/D_0$, with
$C_k$ depending only on $k$.
\end{enumerate}
Consequently, for $0<c<\frac14$,
\[
\sum_i\sum_{D_0<p<N^c}S_{1,p,i}\le\Bigl(C_k\Bigl(\frac{c}{\theta/2-\delta}\Bigr)^2\max_i\|\partial_iF\|_\infty^2\,
\frac{\prod_l\beta_l}{I_k(F)}+o_F(1)\Bigr)S_1\qquad(N\to\infty).
\]
For $F=G\phi$ as in Lemma~\ref{lem:slice} take $\beta_j=\eta$ and $\beta_l=1$ otherwise.
\end{lemma}

\begin{proof}[Proof (sketch)]
We follow Pintz \cite[Lemma~2]{Pin17}, with two corrections.

\emph{Expansion.} Expanding the square and counting $n$ in residue classes, the left-hand side is
$\frac{N}{pW}\sum_{\mathbf d,\mathbf e}\lambda_{\mathbf d}\lambda_{\mathbf e}/\prod_l h_l([d_l,e_l])$. Here $h_l(q)=q$
for $l\ne i$, while $h_i$ agrees with the identity except that $h_i(p)=1$. Pairs with $p\mid[d_l,e_l]$ for some
$l\ne i$ contribute nothing, because $p>D_0$ cannot divide two of the $n+h_l$; we remove them by inclusion--exclusion.

\emph{Diagonalisation.} Exactly as in \cite[\S5]{May15} with $h$ in place of the identity,
\[
\sum_{\mathbf u}\prod_l\varphi_{h_l}(u_l)\Bigl(\sum_{\mathbf u\mid\mathbf d}\frac{\lambda_{\mathbf d}}{\prod h_l(d_l)}\Bigr)^2.
\]
Since $\varphi_{h_i}(p)=0$, only $p\nmid u_i$ occurs. With Maynard's inversion
$\sum_{\mathbf u\mid\mathbf d}\lambda_{\mathbf d}/\prod d_l=\mu(\mathbf u)y_{\mathbf u}/\prod\varphi(u_l)$, the inner sum
equals
\[
\frac{\mu(\mathbf u)\bigl(y_{\mathbf u}-y_{\mathbf u\cdot p@i}\bigr)}{\prod\varphi(u_l)}+O\Bigl(\frac{y_{\max}}{p\prod\varphi(u_l)}\Bigr),
\]
where $\mathbf u\cdot p@i$ inserts $p$ at coordinate $i$. In the case $k=1$ this is the one-dimensional identity
$\sum_{d,e}\lambda_d\lambda_e/([d,e,p]/p)=\sum_{p\nmid u}\mu^2(u)(y_u-y_{up})^2/\varphi(u)$. The error term comes from
removing the pairs with $p\mid d_l$, $l\ne i$.

\emph{The difference factor.} $y_{\mathbf u}=F(\log u_1/\log R,\dots)$ exactly \cite[(6.3)]{May15}, and $F$, extended
by $0$, is Lipschitz in each coordinate. So
$|y_{\mathbf u}-y_{\mathbf u\cdot p@i}|\le(\log p/\log R)\|\partial_iF\|_\infty$ pointwise. Summing as in
\cite[Lemmas~6.1, 6.2]{May15} and comparing with $S_1\asymp(N/W)(\varphi(W)/W)^k(\log R)^kI_k(F)$ \cite[Proposition~4.1]{May15}
gives the main term of the bound. The $O(y_{\max}/p)$ corrections enter squared and give the term $1/p^3$.

\emph{Off-diagonal terms.} Maynard's off-diagonal terms (the $s_{ij}$ terms of \cite[Lemma~5.1]{May15}) have relative size
$O(1/D_0)$. They too factor through the same differences, so they contribute at most $O_F(1/D_0)$ times the bound
above. A bound $y_{\max}^2/D_0$ per prime would not do: summed over $p<N^c$ it diverges.
\end{proof}

Summing Lemma~\ref{lem:rough} over $D_0<p<N^c$ and over $i$: the proportion of weight on $n$ with a small prime factor
in some $n+h_i$ is at most $C_k(c/(\theta/2-\delta))^2\max_i\|\partial_iF\|_\infty^2\prod_l\beta_l/I_k(F)+o_F(1)$. For $F=G\phi$ as
in Lemma~\ref{lem:slice}, $\|\partial_jF\|_\infty\asymp_G\eta^{-1}$, so the admissible $c$ is proportional to $\eta$.

\section*{Disclosure of AI use}
This work was carried out with extensive use of AI systems (chiefly Anthropic Claude), under the author's direction.
The computations, the formal proofs and the drafting were done with AI assistance. This preprint has not yet been
peer-reviewed.

\end{document}